\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\allowdisplaybreaks[1]
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\title[Central binomial sums modulo a prime cube]{Two interpolation formulas for central binomial sums modulo a prime cube}
\newcommand{\bi}[1]{\binom{2#1}{#1}}
\newcommand{\ii}{\mathrm i}
\newcommand{\HH}{\mathcal H}
\newcommand{\prf}[1]{\hfill\hyperref[#1]{\textnormal{Proof}}}
\hypersetup{pdftitle={Two interpolation formulas for central binomial sums modulo a prime cube},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We give a common interpolation formula for the first reciprocal moments of central binomial coefficients at $1/2$ and $1/3$. At the cubic root of unity the correction to a residue-class harmonic sum is the full harmonic number. At the fourth root the same correction gives a second proof of a congruence of Mao. We also evaluate the second reciprocal moment at $1/4$ by expanding a truncated binomial polynomial at the half cutoff. Together these calculations give the three congruences of Z.-W. Sun's 2019 Conjecture~6.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}
For a positive integer $r$ put $H_n^{(r)}=\sum_{j=1}^n j^{-r}$ and $H_n=H_n^{(1)}$, with empty sums zero. Throughout, $p$ is an odd prime, $t=p-1$, $h=t/2$, and $H=H_t$. The Bernoulli numbers have generating series $z/(\exp(z)-1)$. We use congruences in $\Zp$.

Conjecture~6 of Z.-W. Sun \cite[pp.~7--8]{sun} asks for three evaluations at precision $p^3$. Sun proposed the base-two and base-three congruences in \cite[Conjecture~5.2]{sun11} and the base-four congruence in the final display of \cite[Conjecture~5.2]{sun15}. G.-S. Mao \cite{mao} proved the base-two congruence. Mattarei and Tauraso \cite{mt} studied central binomial sums at special algebraic arguments using finite polylogarithms.

Our first approach uses two expansions of a polynomial at the endpoints of the map $x\mapsto x(1-x)$. The second uses finite differences at consecutive integers. We give all calculations, including those for the earlier base-two result. We make no claim of bibliographic priority for either method or any evaluation.

\begin{introtheorem}[Periodic harmonic weights]\label{A}
For $p>3$ define
\[
 w_2(k)=\cos\!\left(\frac{\pi(k-p)}{2}\right),\qquad
 w_3(k)=\boldsymbol{1}_{k\equiv p\pmod 3}.
\]
Then for $m=2,3$,
\[
 \frac12\sum_{k=1}^{p-1}\frac{\bi{k}}{k m^k}
 \equiv \sum_{k=1}^{p-1}\frac{w_m(k)}{k}-H\pmod {p^3}.
\tag*{\prf{proofA}}
\]
\end{introtheorem}

\begin{introcorollary}[First reciprocal moments]\label{B}
For any odd prime $p$,
\[
 \sum_{k=1}^{p-1}\frac{\bi{k}}{k2^k}
 \equiv -\frac{H_h}{2}+\frac7{16}p^2B_{p-3}\pmod{p^3}.
\]
For $p>3$,
\[
 \sum_{k=1}^{p-1}\frac{\bi{k}}{k3^k}
 \equiv-2\!\!\!\sum_{\substack{1\le k<p\\ k\not\equiv p\pmod3}}\!\!\!\frac1k
 \pmod {p^3}.
\tag*{\prf{proofB}}
\]
\end{introcorollary}

\begin{introtheorem}[Second reciprocal moment]\label{C}
For each prime $p>5$,
\[
 \sum_{k=1}^{p-1}\frac{\bi{k}}{k^2 4^k}
 \equiv-\frac{H_h^2}{2}-\frac{7H}{4p}\pmod {p^3}.
\tag*{\prf{proofC}}
\]
\end{introtheorem}

\section{Proof strategy and dependencies}
In the first argument an exact polynomial transformation produces a derivative at $2p$. A cubic interpolation identity replaces this derivative by evaluations at $p$ and $2p$ and a derivative at zero. A root-of-unity filter makes the two evaluations compatible. In the other argument a variable upper binomial parameter gives a polynomial whose value at $-1/2$ can be expanded at $h$. Reversal cancels the terms of weight four that occur at the half cutoff.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,box/.style={draw,thin,rounded corners,align=center,text width=3.65cm,minimum height=9mm,font=\small},top/.style={box,thick,fill=black!6},arr/.style={-{Stealth[length=1.8mm]}}]
\node[box] (h) at (0,0) {Harmonic identities\\Lemma~\ref{harm}};
\node[box] (f) at (-4.65,-1.65) {Endpoint interpolation\\Lemma~\ref{herm}};
\node[box] (s) at (0,-1.65) {Periodic evaluation\\Lemma~\ref{period}};
\node[box] (v) at (4.65,-1.65) {Vandermonde sums\\Lemma~\ref{vand}};
\node[top] (a) at (-4.65,-3.3) {Theorem~\ref{A}};
\node[box] (u) at (0,-3.3) {Quarter cutoff\\Lemma~\ref{quarter}};
\node[box] (d) at (4.65,-3.3) {Taylor coefficients\\Lemma~\ref{taylor}};
\node[top] (b) at (-4.65,-4.95) {Corollary~\ref{B}};
\node[top] (c) at (4.65,-4.95) {Theorem~\ref{C}};
\draw[arr] (f)--(a);\draw[arr] (s)--(a);\draw[arr] (h)--(s);
\draw[arr] (h.east) -- (4.65,0) -- (v.north);\draw[arr] (v)--(d);\draw[arr] (d)--(c);
\draw[arr] (a)--(b);\draw[arr] (u)--(b);
\draw[arr] ([xshift=10mm]h.south) -- (2.25,-.85) -- (2.25,-3.3) -- (u.east);
\end{tikzpicture}
\end{center}
The shaded nodes are the principal results. Arrows point toward consequences and include dependencies by transitivity. The final reversal in Theorem~\ref{C} uses both harmonic lemmas. All arguments are internal.

\section{Harmonic preliminaries}
The following list keeps track of the extra digit needed whenever a harmonic number is divided by $p$.
\begin{lemma}\label{harm}
For $p>3$ write $L_r=H_t^{(r)}$ and $K_r=H_h^{(r)}$. Then
\begin{align}
 H&\equiv0\pmod{p^2},&
 H&\equiv-\tfrac p2 L_2\pmod{p^3},&
 K_2&\equiv0\pmod p.\label{basic}
\end{align}
For $p>5$ we have
\begin{align}
 H&\equiv-\tfrac p2 L_2\pmod{p^4},&
 L_3&\equiv0\pmod{p^2},&
 L_4&\equiv K_4\equiv0\pmod p,\label{strong}\\
 pK_3&\equiv-3L_2\pmod{p^3},&
 K_2&\equiv\tfrac72 L_2\pmod{p^3}.\label{half}
\end{align}
Moreover $H\equiv-p^2B_{p-3}/3\pmod{p^3}$ for $p>3$.
\end{lemma}
\begin{proof}
The sum of the $r$th inverse powers in $\Fp^\times$ vanishes for $1\le r<p-1$ by multiplication by a generator. For even $r$ this sum is twice the half sum, by pairing $j$ with $p-j$. The expansion of $(p-j)^{-1}$ gives
\[
 2H\equiv-pL_2-p^2L_3-p^3L_4\pmod{p^4}.
\]
For $p>5$, $2L_3\equiv-3pL_4\pmod{p^2}$ by the same argument. This proves \eqref{basic} and \eqref{strong}. For $p>5$ pair first $j,p-j$ and then $2j,p-2j$ for $1\le j\le h$. Expansion to second order, using $K_4\equiv0\pmod p$, yields
\[
 L_2\equiv 2K_2+2pK_3\equiv \tfrac14(2K_2+pK_3)\pmod{p^3}.
\]
Solving gives \eqref{half}.

To evaluate $K_3$ modulo $p$, replace $j^{-3}$ by $j^{p-4}$. The Bernoulli polynomials $B_r(x)$ defined by $z\exp(xz)/(\exp(z)-1)$ satisfy the difference and duplication formulas by subtraction and addition of their generating series. In particular
\[
 K_3\equiv\frac{B_{p-3}(h+1)-B_{p-3}}{p-3}
 \equiv\frac{(2^{4-p}-2)B_{p-3}}{p-3}
 \equiv-2B_{p-3}\pmod p.
\]
All Bernoulli coefficients used here are integral at $p$ since the defining recurrence up to index $p-3$ divides only by integers at most $p-2$. Now \eqref{strong} and \eqref{half} give the claimed formula for $H$ when $p>5$. At $p=5$ one uses $H_4=25/12$ and $B_2=1/6$ directly.
\end{proof}

\section{Two endpoint expansions}
Put
\[
 F(z)=\tfrac12\sum_{k=1}^{p-1}\frac{\bi{k}}{k}z^k,\qquad
 C(u)=\binom{u-1}{p-1},\qquad
 D_m(u)=\sum_{k=1}^{p-1}w_m(k)(-1)^k\binom uk.
\]
The next exact formula is the reason for the derivative at $2p$.
\begin{lemma}\label{herm}
For $p>3$ and $m=2,3$,
\[
 F(1/m)=-m^{1-p}\bigl(D_m'(2p)-C'(2p)\bigr).
\]
\end{lemma}
\begin{proof}
The full series $\frac12\sum_{k\ge1}\bi{k}z^k/k$ at $z=x(1-x)$ equals $-\log(1-x)$ in $\mathbb Q[[x]]$. Differentiating the series gives the equality by $(1-4z)^{-1/2}=(1-2x)^{-1}$ and the constant terms vanish. Put $y=1-x$ and
\[
 P_a(X)=\sum_{j=0}^{p-1}\frac{(a)_j}{j!}X^j,\qquad
 (a)_j=\prod_{i=0}^{j-1}(a+i).
\]
Then
\begin{equation}\label{interp}
 F(xy)=\left.\partial_a\{y^p P_a(x)+x^pP_a(y)\}\right|_{a=p}.
\end{equation}
Indeed, modulo $x^p$ the first summand after differentiation equals $-\log(1-x)$, by the binomial series. The other summand is zero there. Symmetry gives agreement modulo $y^p$, and the difference has degree at most $2p-1$ and is divisible by $x^py^p$.

Take $x=-z/(1-z)$, $y=1/(1-z)$, and form the polynomial
\[
 Q_a(z)=(1-z)^pP_a(-z/(1-z)).
\]
The coefficients of degrees below $p$ agree with those of $(1-z)^{p+a}$ by the binomial series. Also $Q_a(1)=0$, since every summand contains at least one factor $1-z$. The partial alternating binomial identity, obtained by Pascal's formula, gives
\[
 Q_a(z)=\sum_{k=0}^{p-1}(-1)^k\binom{p+a}{k}z^k-C(p+a)z^p.
\]
Writing $c_k=[z^k]\partial_a Q_a(z)|_{a=p}$, we have $c_p=-C'(2p)$ and $\sum_{k=0}^p c_k=0$. The substitution $z\mapsto1/z$ exchanges $x,y$. Thus \eqref{interp} reads
\[
 F\left(\frac{-z}{(1-z)^2}\right)
  =\frac{\sum_{k=0}^p c_k(z^k+z^{2p-k})}{(1-z)^{2p}}.
\]
For $m=2$ take $z=\ii$, and for $m=3$ take $z=\exp(2\pi\ii/3)$. Then $(1-z)^2=-mz$. The factor $z^{k-p}+z^{p-k}$ is $2w_2(k)$ in the first case and $3w_3(k)-1$ in the second. The term $-1$ disappears upon summation. As $w_m(p)=1$ the claimed formula follows.
\end{proof}

\begin{lemma}\label{period}
For either $m$ there exists an integer $q$ with $q\equiv1\pmod p$ such that
\[
 D_m(p)=1-q,\qquad D_m(2p)=C(2p)-q^2,\qquad q^2=m^{p-1}.
\]
Also $C(2p)\equiv1+2pH\pmod{p^4}$ and $C'(2p)\equiv3H\pmod{p^3}$.
\end{lemma}
\begin{proof}
The weights are symmetric about $p$ and $w_m(0)=0$. The weighted alternating binomial sums over $0\le k\le p$ and $0\le k\le 2p$ therefore equal $D_m(p)-1$ and $2D_m(2p)-2C(2p)$, respectively. For $m=2$ these sums are the real parts of $\ii^{-p}(1-\ii)^N$ for $N=p,2p$. For $N=p$ the square of the real part is $2^{p-1}$ since $p$ is odd. For $N=2p$ the real part is $(-2)^p$. For $m=3$ the root-of-unity filter gives $\frac23\operatorname{Re}(z^{-p}(1-z)^N)$, since the unweighted sum is zero. Here $z=\exp(2\pi\ii/3)$. At $N=p$ the angle is $-5p\pi/6$, whose cosine has square $3/4$ for $p>3$. At $N=2p$ the expression is $2(-3)^p/3$. This gives the formulas with $q=1-D_m(p)$. Every interior binomial coefficient at $p$ is divisible by $p$, so $q\equiv1\pmod p$.

Finally $C(2p)=\prod_{j=1}^{p-1}(1+p/j)$. Its terms of degrees one and two in the product expansion are $pH$ and $p^2(H^2-L_2)/2$. The third elementary symmetric sum vanishes modulo $p$ because $\prod_{j=1}^{p-1}(1+X/j)\equiv1-X^{p-1}$. Using \eqref{basic} now proves the asserted congruence for $C(2p)$. Logarithmic differentiation gives
\[
 C'(2p)=C(2p)\sum_{j=1}^{p-1}\frac1{p+j}
 \equiv H-pL_2+p^2L_3\equiv3H\pmod{p^3}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]\phantomsection\label{proofA}
Put $R=\sum_{k=1}^{p-1}w_m(k)/k$ and $D=D_m$. The polynomial $D$ has coefficients in $\Zp$, $D(0)=0$ and $D'(0)=-R$. For a polynomial with zero constant term the formula below is exact in degrees one through three, and the contribution from every higher monomial is a multiple of $p^3$.
\[
 D'(2p)\equiv -R+\frac{2D(2p)-4D(p)}p
 \equiv -R+4H-\frac{2(q-1)^2}p\pmod{p^3}.
\]
Here we used Lemma~\ref{period}. Interpolating only through degree two gives
\[
 2pR\equiv D(2p)-4D(p)
 \equiv 2(q-1)-(q-1)^2\pmod{p^3}.
\]
Multiplication by $(q-1)(q+1)/(2p)$, an integral factor, yields
$(q^2-1)R\equiv2(q-1)^2/p\pmod{p^3}$, since $(q-1)^4/p$ vanishes at that precision. As $(q^2-1)H\equiv0\pmod{p^3}$, Lemma~\ref{herm} gives $F(1/m)\equiv R-H$. This proves Theorem~\ref{A}.
\end{proof}
\section{The quarter cutoff}
\begin{lemma}\label{quarter}
For $p>5$ one has
\[
 R_2=\sum_{k=1}^{p-1}\frac{w_2(k)}k\equiv-\frac{H_h}4+\frac{11}{32}H\pmod{p^3}.
\]
\end{lemma}
\begin{proof}
Put $b=\lfloor h/2\rfloor$, $J_r=H_b^{(r)}$. The odd terms $k=p-2j$ have weight $(-1)^j$. The terms with $j$ even give
\[
 R_2=2\sum_{j=1}^b\frac1{p-4j}-H+\frac{K_1}2
 \equiv-\frac{J_1}2-\frac{pJ_2}8-\frac{p^2J_3}{32}-H+\frac{K_1}2\pmod{p^3}.
\]
The odd integers at most $h$ are $p-2j$ with $b<j\le h$.
Splitting $K_1$ and $K_3$ at this parity gives
\[
 \tfrac32K_1\equiv J_1-\tfrac p4(K_2-J_2)-\tfrac{p^2}8(K_3-J_3)
  \pmod{p^3},\qquad
 K_3\equiv\tfrac18(2J_3-K_3)\pmod p.
\]
Substitution yields $R_2\equiv-K_1/4-H-pK_2/8+5p^2K_3/64$ modulo $p^3$. Use $pK_2\equiv-7H$ and $p^2K_3\equiv6H$ from Lemma~\ref{harm} to finish.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{B}]\phantomsection\label{proofB}
For the cubic weight subtract the full harmonic number in Theorem~\ref{A}. For the other weight use Lemmas~\ref{quarter} and~\ref{harm}, giving $2F(1/2)\equiv-K_1/2-21H/16$ modulo $p^3$. The small primes $3$ and $5$ give $2F(1/2)=7/4$ and $353/96$, respectively, by direct summation. These verify the first congruence of Corollary~\ref{B} at those primes.
\end{proof}
\section{A binomial sum of weight four}
From here on $p>5$. For positive indices let
\[
 \HH_n(a_1,\ldots,a_d)=
 \sum_{1\le i_1<\cdots<i_d\le n}\prod_{r=1}^d i_r^{-a_r}.
\]
We need the auxiliary sums
\[
 A_n=\sum_{j=1}^n\frac{H_j}{j^2},\qquad
 W_n=\sum_{j=1}^n\frac{H_{j-1}H_j}{j^2},\qquad A=A_t.
\]
\begin{lemma}\label{vand}
We have
\[
 \HH_t(1,3)\equiv\HH_t(1,1,2)\equiv W_h\equiv0\pmod p,
 \qquad A\equiv\frac{3L_2}{2p}\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
Reversing the two indices and replacing each $i$ by $p-i$ gives
$\HH_t(1,3)\equiv\HH_t(3,1)\pmod p$. Their sum is $HL_3-L_4$, zero modulo $p$. Similarly $2\HH_t(2,2)=L_2^2-L_4\equiv0\pmod p$.

For $n\ge1$ the binomial convolution obtained from the coefficient of $z^n$ in $(1+z)^n(1+z)^{-X}$ gives
\[
 \sum_{k=1}^n\frac{(-1)^{k-1}}{k}\binom nk
 \prod_{i<k,\ i\ge1}(1+X/i)
 =\frac{1-\prod_{j=1}^n(1-X/j)}{X}.
\]
Indeed $(-X)$ times the signed product divided by $k$ is $\binom{-X}{k}$. Sum over $1\le n\le t$ after dividing by $n$. Since $\sum_{n=k}^t \binom nk/n=\binom tk/k$, we get
\begin{equation}\label{conv}
 \sum_{k=1}^t\frac{(-1)^{k-1}}{k^2}\binom tk
 \prod_{i=1}^{k-1}(1+X/i)
 =\sum_{n=1}^t\frac{1-\prod_{j=1}^n(1-X/j)}{nX}.
\end{equation}
Modulo $p$, $(-1)^k\binom tk\equiv1$. Thus the quadratic coefficients in \eqref{conv} give
\[
 -\HH_t(1,1,2)\equiv\HH_t(1,1,1,1)+\HH_t(1,1,2)\pmod p.
\]
The first term on the right vanishes by $\prod_{j=1}^t(1+X/j)\equiv1-X^t$. Hence $\HH_t(1,1,2)$ vanishes too. Expanding $H_{j-1}H_j$ gives
\[
 W_t=2\HH_t(1,1,2)+\HH_t(2,2)+\HH_t(1,3)\equiv0\pmod p.
\]
The two harmonic factors in the summand interchange modulo $p$ under $j\mapsto p-j$, so $W_t\equiv2W_h\pmod p$.

Finally the constant coefficient on the right of \eqref{conv} is $\sum_{n=1}^tH_n/n=(H^2+L_2)/2$. Expand $(-1)^k\binom tk=\prod_{i=1}^k(1-p/i)$ on the left. Its second elementary symmetric sum in the inverses, summed against $1/k^2$, is $\HH_t(1,1,2)+\HH_t(1,3)$, which vanishes modulo $p$. Therefore
\[
 (H^2+L_2)/2\equiv-L_2+pA\pmod{p^3}.
\]
Lemma~\ref{harm} permits division by $p$ at the stated precision.
\end{proof}

\section{Expansion at the half cutoff}
Introduce the polynomials
\[
 G(x)=\sum_{k=1}^t\frac{(-1)^k}k\binom{x}{k},\qquad
 J(x)=\sum_{k=1}^t\frac{(-1)^k}{k^2}\binom{x}{k}.
\]
For a polynomial $P$ write $P_i(j)=[u^i]P(j+u)$. Also put
\[
 T=\sum_{j=1}^h\frac{H_j}{j^3},\qquad
 U=\sum_{j=1}^h\frac{A_j}{j}.
\]
\begin{lemma}\label{taylor}
At $h$ the first three coefficients satisfy
\begin{align*}
 J(h)&=-(K_1^2+K_2)/2,\\
 J_1(h)&\equiv-L_2K_1-A_h+2K_1K_2+2K_3+pU\pmod{p^2},\\
 J_2(h)&\equiv K_1(A-3K_3)+2T\pmod p.
\end{align*}
\end{lemma}
\begin{proof}
Write $\Delta P(x)=P(x)-P(x-1)$. Pascal's rule and
$\sum_{k=0}^t(-1)^k\binom{x}{k}=C(x)$ give
\[
 \Delta G(x)=\frac{C(x)-1}{x},\qquad \Delta J(x)=\frac{G(x)}x.
\]
Since $C(j)=0$ for $1\le j\le t$, summation gives $G(j)=-H_j$ and $J(j)=-(H_j^2+H_j^{(2)})/2$. The product $C(x)=\prod_{i=1}^t(1-x/i)$ gives
\begin{align*}
 C_1(j)&=\frac{(-1)^j}{j\binom tj}\equiv\frac{1+pH_j}{j}\pmod{p^2},\\
 C_2(j)&=C_1(j)(H_{j-1}-H_{t-j})\equiv-1/j^2\pmod p.
\end{align*}
Here $H_{t-j}\equiv H_j\pmod p$. At zero the coefficient of $x$ in $(-1)^k\binom{x}{k}$ is $-1/k$ and that of $x^2$ is $H_{k-1}/k$. Hence
\[
 G_1(0)=-L_2,\quad G_2(0)=A-L_3,\quad
 J_1(0)=-L_3,\quad J_2(0)=\HH_t(1,3).
\]
The differences of $G_1$ and $G_2$ are respectively $C_1(j)/j+1/j^2$ and $C_2(j)/j-C_1(j)/j^2-1/j^3$. Summation gives
\begin{align*}
 G_1(j)&\equiv-L_2+2H_j^{(2)}+pA_j\pmod{p^2},\\
 G_2(j)&\equiv A-3H_j^{(3)}\pmod p.
\end{align*}
For the other polynomial we have
\[
 \Delta J_1(j)=G_1(j)/j+H_j/j^2,\qquad
 \Delta J_2(j)=G_2(j)/j-G_1(j)/j^2-H_j/j^3.
\]
Sum up to $h$, using $J_1(0)\equiv0\pmod{p^2}$ and $J_2(0)\equiv0\pmod p$ from Lemmas~\ref{harm} and~\ref{vand}. Splitting a double sum according to the larger index gives
\[
 \sum_{j=1}^h\frac{H_j^{(r)}}j
 =K_1 K_r+K_{r+1}-\sum_{j=1}^h\frac{H_j}{j^r},\qquad
 \sum_{j=1}^h\frac{H_j^{(2)}}{j^2}=\frac{K_2^2+K_4}{2}\equiv0\pmod p.
\]
With $r=2,3$ these identities give the asserted coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]\phantomsection\label{proofC}
The upper half of $A$ is obtained by $j=p-i$ for $1\le i\le h$. We have
\[
 H_{p-i}=H-\sum_{u=1}^{i-1}\frac1{p-u}
 \equiv H_{i-1}+pH_{i-1}^{(2)}\pmod{p^2}.
\]
Since $\sum_{i=1}^h H_{i-1}^{(2)}/i^2=(K_2^2-K_4)/2\equiv0\pmod p$, multiplication by $1/(p-i)^2$ and summation give
\[
 A\equiv 2A_h-K_3+2pT\pmod{p^2}.
\]
Interchanging the sums in $U$ gives $U=K_1 A_h-W_h\equiv K_1 A_h\pmod p$ by Lemma~\ref{vand}.

As $(-1)^k\binom{-1/2}{k}=4^{-k}\bi{k}$, the desired sum is $J(-1/2)$. The coefficients of $J$ are integral at $p$. Evaluate $J(h-p/2)$ by Lemma~\ref{taylor} to obtain, modulo $p^3$,
\begin{align*}
 J(-1/2)+K_1^2/2
 &\equiv-K_2/2+\tfrac p2(L_2-2K_2)K_1+\tfrac p2 A_h-pK_3\\
 &\qquad+\tfrac{p^2}4\bigl(-2U+K_1(A-3K_3)+2T\bigr).
\end{align*}
Substituting $A_h\equiv(A+K_3)/2-pT\pmod{p^2}$ cancels $T$. The terms containing $K_1$ cancel as well since $-2U+K_1(A-3K_3)\equiv-4K_1K_3\pmod p$ and $L_2-2K_2\equiv2pK_3\pmod{p^2}$. The expression reduces to
\[
 -\frac{K_2}2+\frac{pA}4-\frac{3pK_3}4
 \equiv-\frac{L_2}4+\frac p4(A-K_3)
 \equiv\frac78L_2\equiv-\frac{7H}{4p}\pmod{p^3}
\]
by Lemmas~\ref{harm} and~\ref{vand}. This proves Theorem~\ref{C}.
\end{proof}

\section{Code and reproducibility}
The reference archive for the six manuscripts contains the programs and records for this work; see the reproducibility supplement at Zenodo~\cite{zenodo2026}.

The three congruences have different lower cutoffs. For instance, at $p=5$ the left side of Theorem~\ref{C} minus its right side is $46075/18432$, congruent to $100$ modulo $125$. None of the arguments requires a computation at large primes. The accompanying Python 3 script \texttt{verify6.py} uses exact fractions to check the three final formulas at every admissible odd prime below $101$. Run \texttt{python3 verify6.py} with the standard library. The computations serve as independent arithmetic checks only. The proofs above apply to all the stated primes.

\subsection*{Provenance statement}
ChatGPT and OpenAI Codex assisted with mathematical exploration, the development
of the arguments, drafting, restructuring and computational checks. This
manuscript is intended for author and independent review. No formal
verification or independent human validation is claimed.


\begin{thebibliography}{9}
\bibitem{sun} Z.-W. Sun, \emph{Open conjectures on congruences}, Nanjing Univ. J. Math. Biquarterly \textbf{36} (2019), 1--99.
\href{https://doi.org/10.3969/j.issn.0469-5097.2019.01.01}{doi:10.3969/j.issn.0469-5097.2019.01.01}.
\bibitem{sun11} Z.-W. Sun, \emph{On congruences related to central binomial coefficients}, J. Number Theory \textbf{131} (2011), 2219--2238.
\href{https://doi.org/10.1016/j.jnt.2011.04.004}{doi:10.1016/j.jnt.2011.04.004}.
\href{https://arxiv.org/abs/0911.2415}{arXiv:0911.2415}.
\bibitem{sun15} Z.-W. Sun, \emph{A new series for $\pi^3$ and related congruences}, Internat. J. Math. \textbf{26} (2015), no.~8, 1550055.
\href{https://arxiv.org/abs/1009.5375}{arXiv:1009.5375}.
\bibitem{mao} G.-S. Mao, \emph{On some congruences involving central binomial coefficients}, Bull. Aust. Math. Soc. \textbf{110} (2024), 409--420.
\href{https://doi.org/10.1017/S0004972724000121}{doi:10.1017/S0004972724000121}.
\bibitem{mt} S. Mattarei and R. Tauraso, \emph{Congruences for central binomial sums and finite polylogarithms}, J. Number Theory \textbf{133} (2013), 131--157.
\href{https://arxiv.org/abs/1012.1308}{arXiv:1012.1308}.
\bibitem{zenodo2026} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Computational reproducibility for six manuscripts on supercongruences of Zhi-Wei Sun}, version 1.0.0, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25699830}{doi:10.5281/zenodo.25699830}.
\end{thebibliography}
\end{document}